\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,amsmath,mathrsfs,mathtools}
\usepackage[pagebackref,colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue]{hyperref}
\usepackage[nodisplayskipstretch]{setspace}
\usepackage{graphicx}
\usepackage{fancyhdr}
\usepackage[margin=2.5cm]{geometry}
\usepackage[shortlabels]{enumitem}
\usepackage{cleveref}
\usepackage[usenames,dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}

\theoremstyle{plain}
\newtheorem{thrm}{Theorem}[section]
\newtheorem{prop}[thrm]{Proposition}

\numberwithin{equation}{section}
\allowdisplaybreaks

\newcommand{\Rn}{\mathbb R^n}
\newcommand{\R}{\mathbb R}
\newcommand{\ve}{\varepsilon}
\newcommand{\p}{\partial}

\title[Space-like versus space-time vanishing]{Non-equivalence of space-like and space-time vanishing for the fractional heat equation}
\author{Agnid Banerjee}
\address{School of Mathematical and Statistical Sciences\\ Arizona State University \\ Tempe, AZ 85287-1804\\ USA}
\email{abaner57@asu.edu}

\begin{document}

\begin{abstract}
We record an example generated by ChatGPT 6.2 Astra showing that space-like infinite-order vanishing and space-time infinite-order vanishing are not equivalent for the fractional heat equation. The example arose unexpectedly while the author was searching for literature concerning asymptotics for nonlocal equations.

More precisely, for every $0<s<1$, we exhibit a real potential $V\in C^1$ and a nontrivial solution of
\[
(\partial_t-\Delta)^s u=Vu
\]
whose final trace $u(\cdot,0)$ vanishes to infinite order at the origin but is strictly positive in a punctured neighborhood of the origin. This contrasts with the local parabolic theory, where the two notions of infinite-order vanishing are equivalent for strong unique continuation. The example shows, in particular, that the space-time manner of vanishing assumed in the qualitative and quantitative unique continuation results for the fractional heat equation cannot in general be replaced by infinite-order vanishing on a single time slice.
\end{abstract}

\maketitle

\section{Introduction and Background}

Let
\[
H=\p_t-\Delta,\qquad 0<s<1.
\]
In \cite{ABDG}, Arya, Banerjee, Danielli and Garofalo established a space-like strong unique continuation result for solutions of
\begin{equation}\label{eq:main}
H^s u=Vu.
\end{equation}
Roughly speaking, if a solution vanishes to infinite order at $(0,0)$ in the parabolic space-time sense, then its final trace $u(\cdot,0)$ vanishes identically.  The terminology \emph{space-like} refers to the conclusion, which concerns a fixed time slice; the hypothesis itself involves the behavior of the solution in space-time.

A quantitative counterpart was subsequently obtained by Banerjee and Ghosh in \cite{BG}.  If $u(\cdot,0)\not\equiv0$, they showed that the maximal space-time vanishing order at $(0,0)$ is bounded by
\begin{equation}\label{eq:bg-bound}
C\left(1+\|V\|_{C^1_{(x,t)}}^{1/(2s)}\right).
\end{equation}
As $s\uparrow1$, the exponent in \eqref{eq:bg-bound} converges to $1/2$, in agreement with the sharp dependence on the eigenvalue in the classical vanishing order estimate of Donnelly--Fefferman \cite{DF} and the corresponding dependence on the $C^1$ norm of the potential in the Schr\"odinger setting established by Bakri \cite{Ba}.  Thus both \cite{ABDG} and \cite{BG}, qualitative and quantitative respectively, concern vanishing measured in the full space-time variables.

The proofs in \cite{ABDG,BG} are based on the extension method for the fractional heat operator.  This is the parabolic counterpart of the celebrated Caffarelli--Silvestre extension for the fractional Laplacian \cite{CS}, and was developed independently by Nystr\"om and Sande \cite{NS} and by Stinga and Torrea \cite{ST}.  If $a=1-2s$, the nonlocal equation can be represented through a local degenerate parabolic equation in one additional variable $y>0$, of the form
\begin{equation}\label{eq:extension}
y^a U_t-\operatorname{div}_{x,y}(y^a\nabla_{x,y}U)=0,
\end{equation}
with $u(x,t)=U(x,0,t)$ and $H^su$ represented, up to normalization, by the weighted Neumann datum at $y=0$.  The works \cite{ABDG,BG} extend to the parabolic setting the elliptic strategies developed by Fall--Felli \cite{FF} and in the two works of R\"uland \cite{R1,R2}. While the approach of Fall--Felli is based on the frequency function method of Garofalo--Lin \cite{GL}, that of R\"uland relies on Carleman estimates in the spirit of Aronszajn \cite{Ar}.  More specifically, in \cite{ABDG} the parabolic frequency function approach of Poon \cite{Poon} is adapted to the extension problem and combined with a conditional elliptic-type doubling property and a blow-up argument, while in \cite{BG} a quantitative Carleman estimate for the extension problem is combined with quantitative monotonicity in time and compactness.

We next recall the corresponding local picture.  The parabolic unique continuation result relevant to the space-like problem was established by Escauriaza and Fern\'andez in \cite{EF}; its quantitative theory, including doubling properties and two-sphere one-cylinder inequalities, was subsequently developed by Escauriaza, Fern\'andez and Vessella in \cite{EFV}.  Alessandrini and Vessella \cite{AV} then clarified an important point concerning the \emph{manner of vanishing}.  They showed that, for the class of local parabolic operators under consideration, the usual strong unique continuation property implies its space-like counterpart.  Their proof uses their earlier parabolic analogue of the Bers asymptotic expansion.  Since space-time infinite-order vanishing automatically implies infinite-order vanishing on the time slice, the two notions of vanishing are therefore equivalent for the purpose of the local space-like strong unique continuation conclusion.

More concretely, in the local theory the assumption
\begin{equation}\label{eq:sliceflat}
|u(x,0)|=O(|x|^N)\qquad\text{for every }N>0
\end{equation}
is sufficient to force $u(\cdot,0)\equiv0$ under the hypotheses of \cite{AV}.  Thus, although the classical Carleman theory naturally measures vanishing in space-time, no genuine distinction between space-like and space-time infinite-order vanishing remains at the level of the qualitative conclusion.

It is therefore natural to ask whether the space-time hypotheses in \cite{ABDG,BG} can similarly be replaced by \eqref{eq:sliceflat}.  The construction below shows that this is false.  In particular, the local equivalence established through \cite{EF,EFV,AV} breaks down for the fractional heat operator.  More precisely, we prove the following.

\begin{prop}\label{prop:counter}
For every $0<s<1$ there exist a real potential
\[
V\in C^1(B_1\times[-1,0])
\]
and a nontrivial $u\in\operatorname{Dom}(H^s)$ such that
\begin{equation}\label{eq:countereq}
H^su=Vu\qquad\text{in }B_1\times(-1,0],
\end{equation}
while
\begin{equation}\label{eq:flatpositive}
|u(x,0)|=O(|x|^N)\quad\text{for every }N>0,
\qquad
u(x,0)>0\quad\text{for }0<|x|<1.
\end{equation}
Here the second occurrence of $u$ in \eqref{eq:flatpositive} is intended; equivalently, $u(\cdot,0)$ is infinitely flat at the origin but strictly positive on the punctured ball.
\end{prop}

The point of Proposition~\ref{prop:counter} is that the manner of vanishing in \cite{ABDG,BG} is optimal in a genuine sense: in the nonlocal parabolic setting one cannot replace space-time infinite-order vanishing by infinite-order vanishing of a single time trace.

\section{The formal inverse and the strategy}

For a suitable source $f$, define
\begin{equation}\label{eq:Is}
I_sf(x,t)=\frac1{\Gamma(s)}\int_0^\infty
\tau^{s-1}e^{\tau\Delta}f(x,t-\tau)\,d\tau.
\end{equation}
The operator is causal: only times preceding $t$ enter the integral.  On the Fourier side its multiplier is $(|\xi|^2+i\sigma)^{-s}$, and hence
\begin{equation}\label{eq:inverse}
H^sI_sf=f
\end{equation}
whenever the inverse belongs to the natural $L^2$ domain.

We begin with the desired final trace.  Choose a real-valued Schwartz function $g$ with zero spatial mean, nonnegative on $B_1$, such that
\begin{equation}\label{eq:g}
g(x)=e^{-1/|x|^2}\quad\text{for }0<|x|\le1,
\qquad g(0)=0.
\end{equation}
The zero mean can be arranged by modifying $g$ away from $B_1$ and will only be used to avoid the low-frequency singularity in \eqref{eq:Is}.

A direct attempt to prescribe $u(\cdot,0)=g$ and then set $V=H^su/u$ is not useful near $(0,0)$, since $g$ is smaller than every algebraic power of $|x|$.  We therefore separate the two roles and write
\begin{equation}\label{eq:decomp}
u=b+\ve v.
\end{equation}
The function $v$ will carry the final trace,
\begin{equation}\label{eq:vjob}
v(\cdot,0)=g,
\end{equation}
whereas $b$ will satisfy
\begin{equation}\label{eq:bjob}
H^sb=0\ \text{ near }t=0,\qquad b(\cdot,0)=0,
\qquad b_t(\cdot,0)<0\ \text{ on }B_1.
\end{equation}
The last two properties imply a lower bound $b(x,t)\gtrsim -t$ for $t<0$.  Thus $b$ does not change the prescribed trace, but it protects the denominator in the quotient defining $V$.

The possibility of \eqref{eq:bjob} is the genuinely nonlocal feature.  For the local heat equation, $Hb=0$ and $b(\cdot,0)=0$ would give $b_t(\cdot,0)=\Delta b(\cdot,0)=0$.

\section{Construction of $b$}

Choose $w$ smooth and compactly supported in the time interval $(-2,-1)$ and define, for $1<r<2$,
\begin{equation}\label{eq:f0}
f_0(x,-r)=\Gamma(s)r^{1-s}Hw(x,-r),
\end{equation}
extending $f_0$ by zero elsewhere.  Let
\begin{equation}\label{eq:bdef}
b=I_sf_0.
\end{equation}
Since the source $f_0$ is supported away from the final time, \eqref{eq:inverse} gives
\begin{equation}\label{eq:bcaloric}
H^sb=0
\end{equation}
for $t$ close to zero.

We next explain the factor $r^{1-s}$ in \eqref{eq:f0}.  At $t=0$, the factor $r^{s-1}$ in \eqref{eq:Is} cancels it exactly.  Let
\[
F(r)=e^{r\Delta}w(\cdot,-r).
\]
By the differentiation rule for the heat semigroup and the chain rule, we have
\begin{equation}\label{eq:Fprime}
\begin{aligned}
F'(r)&=\left(\frac{d}{dr}e^{r\Delta}\right)w(\cdot,-r)
       +e^{r\Delta}\frac{d}{dr}w(\cdot,-r)\\
&=\Delta e^{r\Delta}w(\cdot,-r)-e^{r\Delta}w_t(\cdot,-r)\\
&=e^{r\Delta}(\Delta w-w_t)(\cdot,-r)\\
&=-e^{r\Delta}Hw(\cdot,-r).
\end{aligned}
\end{equation}
Here we have used the fact that the heat semigroup commutes with the Laplacian. Since $w$ is compactly supported in time in $(-2,-1)$, we have $F(1)=F(2)=0$. Consequently, substituting \eqref{eq:f0} into \eqref{eq:Is} at $t=0$ and using \eqref{eq:Fprime}, we obtain
\begin{equation}\label{eq:bzero}
\begin{aligned}
b(x,0)&=\int_1^2e^{r\Delta}Hw(x,-r)\,dr\\
&=-\int_1^2F'(r)(x)\,dr=F(1)(x)-F(2)(x)=0.
\end{aligned}
\end{equation}

For $t\ne0$ the cancellation is no longer exact.  With $r=\tau-t$, define $F_t(r)=e^{(r+t)\Delta}w(\cdot,-r)$ for $|t|<1$. The same calculation gives $F_t'(r)=-e^{(r+t)\Delta}Hw(\cdot,-r)$. Thus one obtains
\begin{equation}\label{eq:bAt}
b(x,t)=-\int_1^2A(r,t)F_t'(r)(x)\,dr,
\qquad
A(r,t)=\left(\frac r{r+t}\right)^{1-s}.
\end{equation}
The boundary term vanishes, and integration by parts gives
\begin{equation}\label{eq:bformula}
b(x,t)=(1-s)t\int_1^2
r^{-s}(r+t)^{s-2}e^{(r+t)\Delta}w(x,-r)\,dr.
\end{equation}
In particular,
\begin{equation}\label{eq:bt}
b_t(x,0)=(1-s)\int_1^2r^{-2}e^{r\Delta}w(x,-r)\,dr.
\end{equation}

We emphasize that the derivation of \eqref{eq:bt} crucially uses the fact that $w(\cdot,t)\equiv0$ for $t\geq-1$. In particular, the time support of $w$ is separated from $t=0$, so that the integration interval in \eqref{eq:bformula} is fixed and $r+t$ is bounded away from zero for $t$ close to zero. This justifies differentiation under the integral sign without encountering the singularity of the fractional heat kernel at zero time lag.

It remains to arrange the sign.  Let $\eta\in C_c^\infty((1,2))$ be nonnegative and nonzero, and let $\varphi\in C_c^\infty(\Rn)$ be nonnegative with support sufficiently far from $B_1$.  Set
\begin{equation}\label{eq:wchoice}
w(x,-r)=-\eta(r)\Delta\varphi(x).
\end{equation}
Writing
\[
G_r(y)=(4\pi r)^{-n/2}e^{-|y|^2/(4r)},
\]
we have
\begin{equation}\label{eq:heatlap}
e^{r\Delta}\Delta\varphi(x)=
\int_{\Rn}\left(\frac{|x-z|^2}{4r^2}-\frac n{2r}\right)
G_r(x-z)\varphi(z)\,dz.
\end{equation}
If $\operatorname{supp}\varphi$ is sufficiently far from $B_1$, the factor in parentheses is positive for $|x|\le1$ and $1\le r\le2$.  Hence
\[
e^{r\Delta}w(x,-r)<0,
\]
and \eqref{eq:bt} yields
\begin{equation}\label{eq:btsign}
b_t(x,0)<0\qquad\text{on }\overline{B_1}.
\end{equation}
It follows that there exist $c>0$ and $0<\delta<1/2$ such that
\begin{equation}\label{eq:blower}
b(x,t)\ge c(-t),
\qquad |x|\le1,\quad -\delta\le t\le0.
\end{equation}

\section{Construction of $v$}

We now construct $v$ in \eqref{eq:decomp}.  Since we only seek a $C^1$ potential, it is enough to make the second source vanish cubically at the final time.  The idea is to choose a source with separated space and time variables so that the map taking its spatial factor to the final trace of $v$ can be explicitly inverted.  To this end, we introduce the exponential factor $e^t$, which not only ensures exponential decay as $t\to-\infty$, but also converts the heat semigroup in the representation of $I_s$ at $t=0$ into the shifted semigroup $e^{-\tau(1-\Delta)}$.  As we shall see below, this allows us to prescribe the final trace by inverting a Bessel potential operator.  Accordingly, put
\begin{equation}\label{eq:f1}
f_1(x,t)=\frac{\Gamma(s)}{\Gamma(3+s)}(-t)^3e^t h(x),
\qquad t\le0,
\end{equation}
with a harmless smooth cutoff for positive times, and set
\begin{equation}\label{eq:vdef}
v=I_sf_1.
\end{equation}
We determine $h$ by imposing \eqref{eq:vjob}.  From \eqref{eq:Is} and \eqref{eq:f1},
\begin{align}
 v(\cdot,0)
 &=\frac1{\Gamma(3+s)}\int_0^\infty
 \tau^{2+s}e^{-\tau}e^{\tau\Delta}h\,d\tau \notag\\
 &=\frac1{\Gamma(3+s)}\int_0^\infty
 \tau^{2+s}e^{-\tau(1-\Delta)}h\,d\tau.
 \label{eq:vtrace1}
\end{align}
Taking the spatial Fourier transform gives
\begin{align}
\widehat v(\xi,0)
&=\frac{\widehat h(\xi)}{\Gamma(3+s)}
\int_0^\infty\tau^{2+s}e^{-\tau(1+|\xi|^2)}\,d\tau \notag\\
&=(1+|\xi|^2)^{-(3+s)}\widehat h(\xi),
\label{eq:vtrace2}
\end{align}
where we used the Gamma integral.  Thus
\begin{equation}\label{eq:vtrace3}
v(\cdot,0)=(1-\Delta)^{-(3+s)}h.
\end{equation}
The desired choice is therefore
\begin{equation}\label{eq:hchoice}
h=(1-\Delta)^{3+s}g.
\end{equation}
With \eqref{eq:hchoice}, we have exactly
\begin{equation}\label{eq:vtracefinal}
v(\cdot,0)=g.
\end{equation}
Since $g$ is Schwartz, so is $h$.  Moreover, differentiation under the integral in \eqref{eq:Is} gives, after decreasing $\delta$ if necessary,
\begin{equation}\label{eq:vclose}
|v(x,t)-g(x)|\le M(-t),
\qquad |x|\le1,\quad -\delta\le t\le0.
\end{equation}

\section{Putting the pieces together}

\subsection{Verification of the global Sobolev regularity}

Before assembling the solution, we verify that both $b$ and $v$
belong to $\operatorname{Dom}(H^s)$. This also justifies the use
of \eqref{eq:inverse} in the preceding sections. By
\eqref{eq:wchoice}, $w(\cdot,t)$ has zero spatial mean for every
$t$, and hence so does $f_0(\cdot,t)$. Likewise, by
\eqref{eq:hchoice},
\[
\widehat h(0)=\widehat g(0)=0,
\]
so that $f_1(\cdot,t)$ has zero spatial mean for every $t$.
Both sources belong to $L^2(\R^{n+1})$ and satisfy
\[
\int_{\R^{n+1}}(1+|x|)|f_j(x,t)|\,dx\,dt<\infty,
\qquad j=0,1.
\]
Here we choose the smooth cutoff in the definition of $f_1$
so that $f_1$ vanishes for sufficiently large positive times.
Using the cancellation in the spatial variable, we obtain
\[
|\widehat f_j(\xi,\sigma)|
\leq C\int_{\R^{n+1}}|e^{-ix\cdot\xi}-1|
|f_j(x,t)|\,dx\,dt
\leq C|\xi|.
\]

Now, for either source $f=f_j$, the Fourier multiplier
representation of $I_s$ gives
\[
\int_{\R^{n+1}}|\widehat{I_sf}(\xi,\sigma)|^2\,d\xi\,d\sigma
=
\int_{\R^{n+1}}
\frac{|\widehat f(\xi,\sigma)|^2}
{(|\xi|^4+\sigma^2)^s}\,d\xi\,d\sigma.
\]
On the region $|\xi|^4+\sigma^2\geq1$, the integral is bounded
by the squared $L^2$ norm of $\widehat f$. On the complementary
region, since $0<s<1$, the cancellation estimate yields
\[
\frac{|\widehat f(\xi,\sigma)|^2}
{(|\xi|^4+\sigma^2)^s}
\leq C\frac{|\xi|^2}{|\xi|^4+\sigma^2}.
\]
Thus, to establish integrability near the origin, it suffices
to show that
\[
\int_{B_1}\int_{-1}^1
\frac{|\xi|^2}{|\xi|^4+\sigma^2}\,d\sigma\,d\xi<\infty.
\]
To this end, for $0<|\xi|<1$, we split the integral in
$\sigma$ as follows:
\begin{align*}
&\int_{-1}^1
\frac{|\xi|^2}{|\xi|^4+\sigma^2}\,d\sigma\\
&\quad=2\int_0^{|\xi|^2}
\frac{|\xi|^2}{|\xi|^4+\sigma^2}\,d\sigma
+2\int_{|\xi|^2}^1
\frac{|\xi|^2}{|\xi|^4+\sigma^2}\,d\sigma\\
&\quad\leq \frac{2}{|\xi|^2}
\int_0^{|\xi|^2}d\sigma
+2|\xi|^2\int_{|\xi|^2}^1\frac{d\sigma}{\sigma^2}\\
&\quad=2+2|\xi|^2
\left(\frac{1}{|\xi|^2}-1\right)\\
&\quad\leq 4.
\end{align*}
Consequently,
\[
\int_{B_1}\int_{-1}^1
\frac{|\xi|^2}{|\xi|^4+\sigma^2}\,d\sigma\,d\xi
\leq 4|B_1|<\infty.
\]
We note that the singularity of order $|\xi|^{-2}$ in the
region $|\sigma|\leq|\xi|^2$ is compensated by the length
of the corresponding time-frequency interval. In particular,
the above argument works in every spatial dimension $n\geq1$.

We have thus shown that $I_sf\in L^2(\R^{n+1})$. Moreover,
by the Fourier multiplier representation of $I_s$,
\[
\int_{\R^{n+1}}(|\xi|^4+\sigma^2)^s
|\widehat{I_sf}(\xi,\sigma)|^2\,d\xi\,d\sigma
=
\int_{\R^{n+1}}|\widehat f(\xi,\sigma)|^2\,d\xi\,d\sigma
<\infty.
\]
Consequently,
\[
b,v\in\operatorname{Dom}(H^s),\qquad
H^sb=f_0,\qquad H^sv=f_1
\]
in $L^2(\R^{n+1})$. In particular, $u=b+\ve v$ belongs to
$\operatorname{Dom}(H^s)$, and hence also to the fractional
parabolic energy space $\operatorname{Dom}(H^{s/2})$.

\subsection{Construction of the potential}

Choose $\ve>0$ so small that $\ve M\le c/2$ and define $u$ by \eqref{eq:decomp}.  Combining \eqref{eq:blower} and \eqref{eq:vclose},
\begin{equation}\label{eq:ulower}
u(x,t)\ge \frac c2(-t)+\ve g(x),
\qquad |x|\le1,\quad -\delta\le t\le0.
\end{equation}
In particular, $u(x,t)>0$ for $t<0$.  Since $H^sb=0$ on this cylinder and $H^sv=f_1$,
\begin{equation}\label{eq:Hsu}
H^su=\ve f_1.
\end{equation}
We may therefore define
\begin{equation}\label{eq:Vdef}
V(x,t)=\frac{\ve f_1(x,t)}{u(x,t)},\qquad t<0,
\qquad V(x,0)=0.
\end{equation}

At this point all ingredients of the construction have been introduced.  The following picture summarizes their different roles.  The upper line represents the remote source $f_0$, supported in $(-2,-1)$, whose memory through $I_s$ produces $b$ near the final slice even though $H^sb=0$ there.  The lower line represents the source $f_1$, which vanishes cubically and is chosen so that $v(\cdot,0)=g$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.35cm,y=1cm,>=Latex,font=\small]
  \draw[->] (-3.1,0) -- (1.3,0) node[right] {$t$};
  \draw (-2,0.08)--(-2,-0.08) node[below=4pt] {$-2$};
  \draw (-1,0.08)--(-1,-0.08) node[below=4pt] {$-1$};
  \draw (0,0.08)--(0,-0.08) node[below=4pt] {$0$};
  \draw[line width=3pt] (-2,0)--(-1,0);
  \node[above=5pt] at (-1.5,0) {$\operatorname{supp}_t f_0$};
  \draw[->,bend left=18] (-1.25,0.25) to (-0.18,0.72);
  \node[align=center,anchor=west] at (-0.2,0.9)
       {$b=I_sf_0$, \quad $H^sb=0$ near $t=0$\\[-1pt]
        $b(\cdot,0)=0$, \quad $b_t(\cdot,0)<0$};

  \node[draw,rounded corners,align=center,minimum width=3.7cm,minimum height=1.0cm]
       (b) at (-1.7,-1.55) {$b$ supplies the lower bound\\$b(x,t)\ge c(-t)$};
  \node[draw,rounded corners,align=center,minimum width=3.7cm,minimum height=1.0cm]
       (v) at (2.7,-1.55) {$v=I_sf_1$ carries the trace\\$v(\cdot,0)=g$};
  \node[draw,rounded corners,align=center,minimum width=4.0cm,minimum height=1.0cm]
       (u) at (0.5,-3.25) {$u=b+\ve v$\\$u\gtrsim(-t)+\ve g(x)$};
  \node[draw,rounded corners,align=center,minimum width=4.0cm,minimum height=1.0cm]
       (V) at (0.5,-4.9) {$V=\ve f_1/u$\\$V\in C^1$};
  \draw[->] (b) -- (u);
  \draw[->] (v) -- (u);
  \draw[->] (u) -- (V);
\end{tikzpicture}
\caption{The two components in the construction.  The function $b$ is invisible in the final trace but protects the denominator for $t<0$; the function $v$ prescribes the infinitely flat trace.}
\label{fig:construction}
\end{figure}

We finish the proof of Proposition~\ref{prop:counter} by checking the regularity of $V$.  From \eqref{eq:f1} and \eqref{eq:ulower},
\begin{equation}\label{eq:Vzero}
|V(x,t)|\le C(-t)^2.
\end{equation}
All first derivatives of $u$ are bounded on the closed short cylinder, while \eqref{eq:ulower} gives
\[
\frac1u\le \frac C{-t},
\qquad
\left|D_{x,t}\frac1u\right|\le C(-t)^{-2}.
\]
Also,
\[
|f_1|\le C(-t)^3,
\qquad
|D_{x,t}f_1|\le C(-t)^2.
\]
The product rule applied to \eqref{eq:Vdef} therefore yields
\begin{equation}\label{eq:DV}
|D_{x,t}V(x,t)|\le C(-t).
\end{equation}
It follows from \eqref{eq:Vzero}--\eqref{eq:DV} that the extension $V(x,0)=0$ belongs to $C^1$.

Finally, \eqref{eq:bzero} and \eqref{eq:vtracefinal} give
\begin{equation}\label{eq:finaltrace}
u(x,0)=\ve g(x).
\end{equation}
By \eqref{eq:g}, the final trace vanishes to infinite order at $x=0$ but is strictly positive for $0<|x|<1$.   To obtain the conclusion on $B_1\times(-1,0]$,
we assume without loss of generality that $\delta<1$
and consider the parabolic rescaling
\[
\widetilde u(x,t)=u(\sqrt{\delta}\,x,\delta t),
\qquad
\widetilde V(x,t)=\delta^s V(\sqrt{\delta}\,x,\delta t).
\]
By the scaling property of $H^s$, we have
\[
H^s\widetilde u=\widetilde V\widetilde u
\qquad\text{in }B_1\times(-1,0].
\]
Moreover, $\widetilde u\in\operatorname{Dom}(H^s)$
and $\widetilde V\in C^1(B_1\times[-1,0])$.
Since
\[
\widetilde u(x,0)=\ve g(\sqrt{\delta}\,x),
\]
the required properties of the final trace are preserved
under this rescaling. This proves
Proposition~\ref{prop:counter}.

\section*{Acknowledgments}
As previously mentioned, this example arose unexpectedly during a literature search
on asymptotic properties of nonlocal  equations
using ChatGPT. The present note is not intended for journal
publication but is being made available solely to bring
this example to the attention of the mathematical community.

\end{document}